\documentclass[11pt,letterpaper]{article}
\usepackage[margin=1in,top=.92in,bottom=.86in]{geometry}
\usepackage{amsmath,amssymb,amsthm,booktabs}
\usepackage[hidelinks,pdfauthor={Eric Dwares},pdftitle={The covering number C(14,8,4)}]{hyperref}
\newtheorem{theorem}{Theorem}
\newtheorem{lemma}[theorem]{Lemma}
\newcommand{\lead}[1]{\par\medskip\noindent\textbf{#1.}\enspace}
\newcommand{\ceil}[1]{\left\lceil #1\right\rceil}
\newcommand{\U}{\mathcal U}
\begin{document}
\begin{center}
{\LARGE The covering number $C(14,8,4)$\par}
\medskip
{\large\href{https://orcid.org/0009-0003-5827-8056}{Eric Dwares}\par}
\smallskip
{\small 21 December 2026\quad$\cdot$\quad Version~1.0}
\end{center}

\begin{center}\textbf{Abstract}\end{center}
\vspace{-.6em}
\begin{quotation}
\noindent
We give a computer-assisted proof that $C(14,8,4)=24$, establishing
the optimality of R.~Belic's 1997 covering. In a covering with 23 blocks, two points of
degree 13 would occur together in exactly six blocks. We enumerate the
possible families of 20 blocks meeting this pair. In every case the
uncovered quadruples require at least 27 point incidences in the
remaining three blocks, which supply only 24.
\end{quotation}

\section{The problem and the counting bound}
Write $C(v,k,t)$ for the least number of $k$-subsets (blocks) of a $v$-set
needed to cover all its $t$-subsets. A block covers a set if it contains it.
\begin{theorem}
$C(14,8,4)=24$.
\end{theorem}
Dai, Li and Toulouse~\cite{dlt} reported the bounds $23\le C(14,8,4)\le24$.
The lower bound follows from $C(13,7,3)=13$~\cite[Table~3]{gkp}.
Indeed, the blocks through any point, with that point deleted, form a
triple covering called its \emph{link}. Counting incidences gives
$\lceil14\cdot13/8\rceil=23$. Gippini Requeijo~\cite{gip}
studies coverings by classifying links at points of minimum degree.
Here we consider two such links together, as in~\cite{dwares}.

Belic's construction~\cite{belic} is given below. Each string denotes
one block, with $\mathtt{A},\ldots,\mathtt{E}$ representing
$10,\ldots,14$. Together they cover all $\binom{14}{4}=1{,}001$ quadruples.
\begin{center}
\renewcommand{\arraystretch}{1.06}
\begin{tabular}{@{}llll@{}}
\texttt{123456BC} & \texttt{123569AE} & \texttt{123578CD} & \texttt{124567DE}\\
\texttt{124589AC} & \texttt{124689BE} & \texttt{12579ABD} & \texttt{1257BCDE}\\
\texttt{134678BD} & \texttt{1349ABCE} & \texttt{13789ADE} & \texttt{14679ACD}\\
\texttt{1568ABCE} & \texttt{23468ACE} & \texttt{234789DE} & \texttt{23589BCE}\\
\texttt{2367ABDE} & \texttt{2478ABCD} & \texttt{25678ABD} & \texttt{26789CDE}\\
\texttt{345689AB} & \texttt{3457ACDE} & \texttt{35679BCD} & \texttt{45789BDE}\\
\end{tabular}
\end{center}

\noindent
We allow repeated blocks and count each occurrence as a separate row.
It suffices to exclude 23 rows, since any smaller covering could be
enlarged to that size. The next lemma bounds the number of rows
needed to cover the remaining quadruples.

\begin{lemma}\label{count}
Let $\U$ be a family of four-sets on $V$. For distinct $i,j\in V$, let
$s_{ij}$ count the distinct points outside $\{i,j\}$ that occur together
with $i,j$ in a member of $\U$. If $b$ eight-sets cover $\U$, then
\[
  \sum_{i\in V} d_i\le 8b,\qquad
  d_i=\ceil{\frac{1}{7}\sum_{j\ne i}\ceil{\frac{s_{ij}}{6}}}.
\]
\end{lemma}
\begin{proof}
Write $r_i$ and $r_{ij}$ for the multiplicities of $i$ and of
$\{i,j\}$ in the $b$ rows. Each row through $i,j$ supplies at most
six of the $s_{ij}$ points, so $r_{ij}\ge\lceil s_{ij}/6\rceil$.
Each row through $i$ supplies seven partners. Hence
$7r_i=\sum_{j\ne i}r_{ij}$, and integrality gives $r_i\ge d_i$.
Summing yields $\sum_i d_i\le\sum_i r_i=8b$.
\end{proof}

\newpage
\section{Choosing the two points}
The degree of a point is the number of rows containing it. We first
prove the lower bound in the known equality $C(13,7,3)=13$~\cite[Table~3]{gkp}.

\begin{lemma}\label{link}
$C(13,7,3)\ge 13$.
\end{lemma}
\begin{proof}
Suppose 12 seven-sets cover all triples. Each pair occurs at least
three times, since one block supplies only five of eleven third
points. Each degree is at least $12\cdot3/6=6$. A point of degree six,
called low, meets every other point exactly three times. The degree
sum of 84 forces at least seven lows.

If a point $z$ has degree at least eight, at most four rows avoid
$z$. Each low occupies exactly three of these rows. Two lows cannot
occupy the same three, since this would exhaust their three meetings
without covering their triple with $z$. There are at most four
choices. Hence there are exactly seven lows and six points of degree
seven, called highs.

Encode presence and absence in each low column by $+1$ and $-1$.
Adjoin the all-ones column. Each low column is balanced, and two
have inner product $4\cdot3-2\cdot6-2\cdot6+12=0$. If $m$ of the
eight columns agree up to sign on $r$ rows, negate columns to align
them there. By orthogonality the squared norm of their sum is
$12m\ge rm^2$. Thus at most six agree up to sign on two rows.
On four rows at most two can agree, since three would give equality
but three signs cannot sum to zero on any remaining row.

Suppose two highs meet $\lambda$ times, $3\le\lambda\le7$. Partition the rows
according as they contain both, only the first, only the second or
neither. The class sizes are $\lambda,7-\lambda,7-\lambda,\lambda-2$. Each low occurs in
$t,3-t,3-t,t$ of these rows for some $t\ge1$, by triple coverage.
\begin{itemize}
\setlength\itemsep{1pt}
\item[$\bullet$] If $\lambda=3$, then $t=1$. On the first and last classes
together a low has only three possible patterns. These accommodate
at most six lows.
\item[$\bullet$] If $\lambda=5$, the two middle classes have two rows each.
Each column has equally many plus signs on the two sides. Up to
sign there are only three patterns, one constant and two balanced.
They accommodate at most six columns.
\item[$\bullet$] If $\lambda=6$, each column is constant on the two middle
rows. All eight agree up to sign, exceeding the two-row limit.
\end{itemize}
Only 4 and 7 remain. Fix a high meeting $k$ other highs seven times.
Its pair sum must satisfy
\mbox{$42=7\cdot3+5\cdot4+3k=41+3k$}, impossible for integral $k$.
\end{proof}

\lead{The distinguished pair}
Suppose 23 eight-sets cover the quadruples on 14 points. By Lemma~\ref{link}
every degree is at least 13. Since $23\cdot8=14\cdot13+2$, either one
point has degree 15 or two have degree 14, all others having degree 13.
Each triple needs at least three rows to cover its eleven extensions.
Each row through a pair contains six of its twelve triples.
Thus its multiplicity $\lambda$ satisfies $6\lambda\ge12\cdot3$, so $\lambda\ge6$.

Suppose every pair of degree-13 points meets at least seven times.
In the first case the sum of their multiplicities is
$23\binom82-15\cdot7=539<7\binom{13}2$.
In the second let $h$ count the rows containing both degree-14 points.
The sum is then $23\binom82-2\cdot14\cdot7+h=448+h\ge7\binom{12}2=462$.
Since $h\le14$, equality holds and every pair of degree-13 points meets seven times.
The two degree-14 points always occur together. Deleting both from their
common rows gives fourteen six-sets covering every triple on twelve points,
contrary to~\cite[Theorem~4.4]{gppt}. The appendix excludes this equality case
directly. Hence two degree-13 points $x,y$ meet exactly six times.

\newpage
\section{Enumerating the blocks meeting the pair}
Delete $x,y$ from all rows, leaving a set $V$ of twelve points.
Write $A$ for the six common rows, $B$ for the seven through $x$ alone,
and $C$ for the seven through $y$ alone. Their row sizes are 6, 7
and 7 respectively. Three eight-sets remain. The family $A$ covers
all pairs on $V$, and both $A\cup B$ and $A\cup C$ cover all triples.

\lead{Common rows}
Every $i\in V$ occurs with $x,y$ at least three times. The $6\cdot6$
positions in $A$ force equality. Write $A_i$ for the set of row
indices occupied by $i$. The twelve supports are pairwise intersecting
three-subsets of six indices. Generate them in nondecreasing order of
their binary masks, allowing repetition. Reject disjoint pairs and
any row that cannot finish with size six. The 980 multisets form
seven classes under the $6!$ index permutations, of sizes
$30,180,360,240,20,30,120$.

\lead{One endpoint}
Let $B_i$ be the support of $i\in V$ in the seven new rows. In the
link at $x$ every point has degree at least six, so $|B_i|\ge3$.
Try every choice of the points with $|B_i|=3$, placing them first.
All other supports have size at least four. The sizes sum to 49.
If $|B_i|=3$, the six link rows at $i$ supply 36 partner incidences.
All twelve partners, including $y$, need at least three each. Thus
\[
 |A_i\cap A_j|+|B_i\cap B_j|=3 \qquad (j\in V\setminus\{i\}).
\]
The supports of each triple missed by $A$ must share a new row.
Test each condition as soon as its points are placed. Skip full rows
and use every row with as many vacancies as unplaced points.
Within each group of tied row prefixes, place the next point in an
initial segment. This sorts incidence words in placement order with
1 before 0. Store row masks in nondecreasing order, keeping repeats.

\lead{Matching the endpoints}
For each row permutation preserving the multiset of supports $A_i$, try all
bijections between corresponding equal-support classes. This gives
every point permutation preserving $A$, since each induces a matching
of row occurrences. Choose $g$ taking $B$ to the lexicographically least list $B_0$ in
its orbit. Then $(B,C)$ goes to $(B_0,gC)$. Keeping \emph{all} labeled
second choices ensures that $gC$ is present. The table counts tested
pairs, some equivalent. Here $\U$ consists of the four-sets on $V$
missed by $A\cup B\cup C$.
\begin{center}
\begin{tabular}{@{}crrrrr@{}}
\toprule
Class & $B$ orbits & Labeled $C$ & Pairings & Min.\ $\sum_i d_i$ & At 27\\
\midrule
1 & 15 & 116,640 & 1,749,600 & 28 & 0\\
2 & 52 & 9,684 & 503,568 & 27 & 68\\
3 & 100 & 2,055 & 205,500 & 27 & 90\\
4 & 21 & 1,206 & 25,326 & 32 & 0\\
5 & 31 & 2,565 & 79,515 & 27 & 36\\
6 & 2 & 1,584 & 3,168 & 34 & 0\\
7 & 11 & 438 & 4,818 & 33 & 0\\
\midrule
All & 232 & 134,172 & 2,571,495 & 27 & 194\\
\bottomrule
\end{tabular}
\end{center}
\noindent
In each pairing all twelve demands are at least two and at least
three exceed two. This gives \mbox{$\sum_i d_i\ge 12\cdot2+3=27$}, but Lemma~\ref{count}
allows only $3\cdot8=24$ incidences. This proves Theorem~1.\hfill$\square$

\lead{Verification}
In supplement v1.0 (\href{https://doi.org/10.5281/zenodo.25510313}{doi:10.5281/zenodo.25510313}),
run \texttt{python3 verify.py} to check the construction and regenerate
the table. We used x86-64 Linux, Python~3.12 and \mbox{GCC~14.2}.

\newpage
\section*{Appendix. The equality case in Section 2}
Suppose the two degree-14 points always occur together and every pair
among the other twelve points meets seven times. Deleting both
degree-14 points from their common rows gives fourteen six-sets $J$
covering all triples. Let $R$ be the nine remaining eight-sets. Each
of the twelve points has $13\cdot7-11\cdot7=14$ meetings with the two
distinguished points, so occurs seven times in $J$ and six times in $R$.

Complement each row of $R$ on the twelve points to get nine four-sets
$F$ with point degrees three. For each pair,
$\lambda_F=9-6-6+\lambda_R=4-\lambda_J\le1$,
since it needs at least $\lceil10/4\rceil=3$ rows in $J$ to cover the
triples through it. Thus two rows of $F$ meet at most once. Their
intersection sizes sum to $12\binom32=\binom92$, so every two meet once.

Fix a point $p$. The union of the three rows of $F$ through $p$ misses
exactly two points, $q,r$. Each other row meets those three in distinct
points, leaving one position. The six appearances of $q,r$ fill these
positions. Thus each row of $F$ meets $E=\{p,q,r\}$ exactly once.
Pairs inside $E$ occur four times in $J$. Each member of $E$ has
nine distinct partners in $F$, so pairs from $E$ to its outside
occur three times in $J$.

No row of $R$ contains $E$. The nine quadruples extending $E$ require
three or four rows of $J$ containing $E$. If four do, every other row
meets $E$ at most once. Of the 21 incidences with $E$, twelve are used.
Nine rows therefore meet $E$ once and one misses it. A point in the disjoint row sees zero members of
$E$ there and an odd number in each of its six other rows. The total
is even, contradicting $3\cdot3=9$.

Thus three rows contain $E$, partitioning the outsiders into three
triples. The four other rows through $p$ have outside sizes $4,4,5,5$
after reordering, since one contains $q$ and a different one contains
$r$. Each outsider occurs in two of these rows. Outsiders in different
triples must have intersecting supports to cover their triple with $p$.
Hence if two complementary supports both occur, all their occurrences
belong to one triple and total at most three.

Let $w_i$ be the outside sizes in the order above, and let $n_{ij}$
count outsiders with support $\{i,j\}$. For complementary pairs $ij,kl$
we have $w_i+w_j=9+n_{ij}-n_{kl}$. Thus
$n_{13}=n_{24}$, $n_{14}=n_{23}$ and $n_{34}=n_{12}+1$.
Each equal pair totals at most two. Hence $n_{12}+n_{34}\ge5$, forcing
both types to occur and contradicting the limit of three.\hfill$\square$

\lead{AI assistance}
\mbox{OpenAI} ChatGPT and Codex developed proof arguments, wrote the
code and drafted the text. AI reviews supplied elementary reductions
and checked the enumeration by other methods.

\begingroup\small\setlength{\parskip}{0pt}

\endgroup
\end{document}